\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]

\newcommand{\sgn}{\operatorname{sgn}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Determining Gauge Groups and Matter Representations from Singlet Tensors},pdfsubject={Compact connected images, invariant tensors and the Standard Model matter representation},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Determining Gauge Groups and Matter\\[.14em] Representations from Singlet Tensors}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\UU}{\mathrm{U}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Z}{\mathbb Z}

\newcommand{\cI}{\mathcal I}

\newcommand{\sH}{\mathfrak h}
\newcommand{\sD}{\mathfrak d}

\newcommand{\ex}{\mathop{\bigwedge}\nolimits}
\newcommand{\bthree}{\mathbf 3}
\newcommand{\btwo}{\mathbf 2}
\newcommand{\bone}{\mathbf 1}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can neutral tensors determine the group acting on the individual matter states? We give a fourth-order test for the faithful Standard Model action on any number of copies of its fifteen-dimensional complex matter representation. Among all compact connected unitary images of the given size, one specified alternating three-tensor and two singlet dimensions suffice. The tensor may be fitted in an unknown unitary frame. We give a positive error tolerance and the exact nearest competing fourth count after the cubic tests. All embedded mixed singlet spaces through degree three leave exactly one other connected image up to conjugacy, with $\SO(3)$ colour. A separate test uses only scalar tensor counts after measuring the multiplicity structure of the commutant. For general compact connected images we describe all groups with prescribed embedded mixed singlets through a fixed degree at least four. Finite identification is possible exactly when the connected centre has dimension at most one. In higher central rank we determine the growth of the smallest lattice covolume of a lower-rank subtorus invisible to the tests. The results concern the action on the measured space. They require neither anomaly equations nor a choice of gauge dynamics.
\end{abstract}


\section{Introduction}

The dimension of a three-particle singlet space counts independent invariant couplings in the prescribed slots. The coefficients of even one such state can reveal which one-particle directions participate in those couplings. How much of this information is needed to recover a gauge action?

Consider, for example, an internal space of dimension $45$. Three copies of the fifteen-dimensional Standard Model matter representation give $63$ singlets in the exterior cube and $240$ in the fourth exterior power. A connected group with orthogonal colour has the very same cubic singlets, down to their positions in the tensor space. Its fourth count is $294$. We show that a single suitably chosen vector in the cubic space, together with the two counts, rules out \emph{every} wrong compact connected image. No list of candidate multiplets has to be supplied to this test. The vector encodes the pattern one wishes to test. Using it requires more access than counting singlets.

We distinguish three inverse problems. The first tests a specific action using one tensor and scalar counts. The second discards tensor directions. It uses the algebra of commuting operators or, alternatively, a small collection of character averages on products of group elements. The third takes all embedded mixed singlet spaces up to a cutoff and asks for the entire set of compatible connected groups. The difference is important already for Abelian charges. Two independent circle factors can imitate one rapidly winding circle at every prescribed finite order. The required winding grows with the order. We quantify this obstruction.

\subsection{Precedents and scope}

The invariant-tensor formulation of reconstruction is classical. In the language of Schrijver \cite[Corollary~1.3 and Theorem~2]{Schrijver}, the mixed tensor invariants admit a finite description by generators and contractions. Requiring a group to fix these generators bounds it from above. A proper subgroup may fix additional tensors only at much higher degrees. Excluding these subgroups is part of the inverse problem here. The dimension datum studied by Larsen and Pink \cite{LP} and by An, Yu and Yu \cite{AYY} keeps dimensions and loses embeddings. Even unrestricted dimension data need not identify a reducible representation. Our scalar result uses a specified multiplicity profile and a particular low-dimensional target.

The familiar faithful quotient and its description by a determinant constraint are reviewed in \cite{BH}. The global versions of the Standard Model and their line operators are distinguished in \cite{Tong}. The invariant contractions themselves have a long history. For example, the catalogue in \cite{Bas} includes the words usually denoted $LLE$, $QLD$, $UDD$ and $QQQL$. The statistics of repeated slots matter when comparing commuting superfields with our exterior powers. Charge relations obtained by imposing gauge-invariant interactions without anomaly equations also have precedents \cite{BFV}. We study the inverse from tensor data, including competitors with different simple Lie algebras. No assumption here makes an allowed invariant into a nonzero interaction.

In \cite[Vol.~5, \S1323]{RD}, oriented traces are used with a prescribed multiplet list. The cell energies and contacts in \cite[Vol.~10, BI.6]{RD} select a representation under specific choices of operations. The same section gives a pointwise stabilizer argument with labelled tensors. In \cite[Vol.~13, S08, \S\S2, 23--26]{RD} an exterior-cube count of $468$ singles out the desired image at dimension $90$ after cell and contact tests. The sharp gap there is two. The present comparison dispenses with those selection laws. It uses a calibrated three-tensor or a separate set of tensor counts, and must resolve an additional fourth-order ambiguity. The group need not be given by generators, and no assignment of simple supports enters the first test.

For general images the semisimple step is a consequence of the tensor-square criterion of Zeier and Zimbor\'as \cite[Theorem~16]{ZZ}. We give a short direct argument. The central projection test of \cite[Result~1]{ZZSB} uses supplied Hamiltonians. Related integer conditions govern the order of symmetric unitary designs \cite{LHM,MSSY}. We allow arbitrary derived representations and both balanced and unbalanced tensors. We compute the possible central subspaces from the observations alone.

\section{The matter action and the tests}\label{sec:action}

Let $V$ be a finite-dimensional complex Hilbert space. The unknown is a compact connected subgroup $H\subset\UU(V)$, with its inclusion representation. An abstract action is replaced by its image. Equivalence means conjugacy by one unitary on $V$, used in all tests. Haar measure has mass one. Write
\begin{equation}\label{eq:data}
 P_m(H)=\int_H \ex^m h\,\dd h,\qquad
 b_m(H)=\tr P_m(H)=\dim(\ex^m V)^H .
\end{equation}
Indeed Haar invariance and inversion make $P_m$ the orthogonal projection onto the fixed space. Exterior monomials in distinct orthonormal vectors have norm one. Mixed tensor data are
\begin{equation}\label{eq:mixed}
 \cI_{ab}(H)=\big(V^{\otimes a}\otimes(V^*)^{\otimes b}\big)^H,\qquad
 m_{ab}(H)=\dim\cI_{ab}(H)=\int_H\chi(h)^a\overline{\chi(h)}^{\,b}\,\dd h ,
\end{equation}
where $\chi$ is the character of $V$. A word of degree $a+b$ has $a$ ordinary and $b$ dual slots. Embedded data give the indicated subspaces in the known tensor space. All rank measurements in this paper count complex dimensions.

Take $D=\C^3$, $L=\C^2$ and put
\begin{equation}\label{eq:W}
 Q=(D\otimes L)^*,\qquad U=(\ex^2 D)^*,\qquad
 J=(\ex^2 L)^*,\qquad W=Q\oplus D\oplus U\oplus L\oplus J .
\end{equation}
Let $K=\UU(D)\times\UU(L)$ act by these formulas. For $r\ge1$ write $V_r=W^{\oplus r}$, with identical actions on all copies, and let
\begin{equation}\label{eq:G}
 G_r=\im\{(A,B)\in K:\det A\det B=1\}\ \subset\UU(V_r).
\end{equation}
We also write $K_r$ for the whole image of $K$. The subscript $r$ counts copies with respect to the internal action. If there are two passive spin labels on each of three generations, $r=6$. The group alone cannot split this multiplicity into spin and generations.

To compare with particle notation take $A=z^2\overline{g_3}$ and $B=z^{-3}g_2$ for $(g_3,g_2,z)\in\SU(3)\times\SU(2)\times\UU(1)$. Choosing $z^6=\det A$ gives surjectivity. The kernel consists of $(z^2 I_3,z^3 I_2,z)$ with $z^6=1$. Since $D,L$ occur, the action of $K$ is faithful. Thus $G_r$ is the quotient by $\Z/6\Z$ on $r$ copies of
\begin{equation}\label{eq:list}
 (\bthree,\btwo)_1\oplus(\overline{\bthree},\bone)_2
 \oplus(\overline{\bthree},\bone)_{-4}
 \oplus(\bone,\btwo)_{-3}\oplus(\bone,\bone)_6 .
\end{equation}
All fields here are written in the left-handed convention. The subscripts are integer weights, equal to six times $Q_{\rm el}-T_3$. A gauge-neutral right-handed neutrino is outside this target. Lorentz chirality itself is not inferred from an internal representation.

\subsection{One alternating tensor}

Label the copies by $i=0,\ldots,r-1$ and use indices modulo $r$ for copy labels. Define three unit wedges by using the identity tensor of a space and its dual, divided by the square root of its dimension. In the first case use $D_j\otimes L_k$, in the second $\ex^2D_i$, in the third $\ex^2L_i$. With the slot order indicated this gives
\[
  t_{ijk}\in Q_i\wedge D_j\wedge L_k,\qquad
  u_i\in(\ex^2 D_i)\wedge U_i,\qquad
  v_i\in(\ex^2 L_i)\wedge J_i .
\]
For instance $t_{ijk}=6^{-1/2}\sum_{a,b}q^i_{ab}\wedge d^j_a\wedge l^k_b$ in paired bases. These tensors are fixed by $K_r$. Set
\begin{align}
 s&=r(3r-1)/2,\qquad B_i=10r^2+ri,\qquad A_i=30r^2+ri/4,\nonumber\\
 T&=rs+\sum_i(B_i+A_i),\nonumber\\
 \tau_r&=T^{-1/2}\left(\sum_{i,j}\sqrt{r+i}\ t_{ij,i+j}
                  +\sum_i(\sqrt{B_i}\ u_i+\sqrt{A_i}\ v_i)\right).
 \label{eq:tau}
\end{align}
Different summands have orthogonal occupation patterns, so $\|\tau_r\|=1$. The weights separate the one-particle spaces of the reference action. They are choices of test amplitudes and carry no interpretation as masses.

For $\dim V=15r$ put
\begin{equation}\label{eq:distance}
 e_r(H)=\min_{Z:V_r\to V\ {\rm unitary}}
           \|(I-P_3(H))(\ex^3 Z)\tau_r\|.
\end{equation}
The minimum exists by compactness. In a specified frame one can test that frame directly for sufficiency. The minimum allows for an unknown alignment. Finding it need not be a single laboratory operation.

\begin{theorem}[One cubic tensor and two ranks]\label{thm:main}
Let $H\subset\UU(V)$ be compact and connected, $\dim V=15r$. Define
\begin{equation}\label{eq:counts}
 c_r=r^2(2r+1),\qquad p_r=\frac{r^2(17r^2+3r-2)}6,\qquad
 \Delta_r=\begin{cases}1&r=1,\\7&r=2,\\r^3(r+1)/2&r\ge3.\end{cases}
\end{equation}
Then $H$ is unitarily conjugate to $G_r$ if and only if
\begin{equation}\label{eq:main}
 e_r(H)\le \frac{1}{100000\,r^2},\qquad b_3(H)\le c_r,\qquad
                  |b_4(H)-p_r|<\Delta_r .
\end{equation}
The first two tests force $b_3=c_r$. Among wrong connected images passing them the smallest possible fourth-count distance is exactly $\Delta_r$, even if one requires $e_r=0$. The displayed tolerance on $e_r$ is sufficient and is not claimed sharp.
\end{theorem}

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Copies $r$ & $\dim V$ & $c_r$ & $p_r$ & $\Delta_r$\\
\midrule
1&15&3&3&1\\
2&30&20&48&7\\
3&45&63&240&54\\
6&90&468&3768&756\\
\bottomrule
\end{tabular}
\end{center}
The last row recovers the count of \cite[Vol.~13, S08]{RD} with different auxiliary information. We will prove that even the whole cubic fixed space leaves a choice of image. Section~\ref{sec:lower} shows that the fourth degree is necessary with every mixed tensor of lower degree available.

\section{Recovering the one-particle spaces}\label{sec:cubic}

The proof separates two tasks. A positive test on one tensor puts $H$ inside $K_r$. The ranks then exclude subgroups. The first step has to work when a putative tensor is only approximately fixed, including when the representation has many copies.

For a three-vector $w$ let $C_w:V^*\to\ex^2V$ be contraction and let $\rho_w$ be the one-particle density on $V$, with the convention
\[
 \langle x,\rho_w x\rangle=\|\iota_{x^\dagger} w\|^2 .
\]
Here $x^\dagger$ is the functional given by the Hilbert structure. Thus $\tr\rho_w=3\|w\|^2$ and $\|C_w\|\le\|w\|$, as seen by using a basis starting with $x/\|x\|$ for $x\ne0$. For the relation between one-particle densities and stabilizers see also \cite{Mac}. The density transforms by unitary conjugation.

\begin{lemma}[Separated occupations]\label{lem:rho}
On $Q_i,D_i,U_i,L_i,J_i$ the eigenvalues of $T\rho_{\tau_r}$ are, respectively,
\begin{equation}\label{eq:eigen}
 \frac{r(r+i)}6,\qquad \frac{s+2B_i}3,\qquad
 \frac{B_i}3,\qquad \frac{s}2+A_i,\qquad A_i .
\end{equation}
All $5r$ values are distinct. For $\rho_{\tau_r}$ itself the spectral gap between any two blocks is at least
\begin{equation}\label{eq:gap}
 h=\frac r{6T}>\frac{1}{264r^2},\qquad
                         \|\rho_{\tau_r}\|\le 1/r .
\end{equation}
\end{lemma}
\begin{proof}
In a pair of different summands of \eqref{eq:tau}, deletion of one occupied slot from each never leaves the same pair of blocks. For the $t$ summands any two copy indices fix the third. Hence the one-particle cross terms vanish. Within each summand the density is scalar on each occupied block by invariance and irreducibility under $K$, and its trace there is the occupation number. Summing the weights gives \eqref{eq:eigen}, since the sum over each fixed $j$ or $k$ in the first part is $s$.

In increasing order the five ranges are $Q,U,D,J,L$. Within a range the step is at least $r/6$. The closest upper ranges have separation at least $s/2-r(r-1)/4=r^2/2$. The other separations exceed $r^2$. The claims follow using $40r^3<T<44r^3$ and the upper bound $32r^2$ on \eqref{eq:eigen}.
\end{proof}

\begin{proposition}[A single approximate invariant]\label{prop:align}
If $e_r(H)\le1/(100000r^2)$, then $H$ is conjugate into $K_r$. Conversely every subgroup of $K_r$ fixes $\tau_r$.
\end{proposition}
\begin{proof}
Use a minimizing frame and put $\xi=P_3(H)\tau_r$, $\epsilon=\|\xi-\tau_r\|$. The density $\rho_\xi$ commutes with $H$. By the contraction estimate and Lemma~\ref{lem:rho},
\begin{equation}\label{eq:perturb}
 \|\rho_\xi-\rho_{\tau_r}\|\le (2/\sqrt r+\epsilon)\epsilon=:\eta<h/2 .
\end{equation}
The spectral subspace around each old eigenvalue has the old dimension by the min--max principle. Its projection $R$ differs from the old projection $P$ by at most $\delta=\eta/(h-\eta)$. Indeed apply $\rho_\xi-\lambda I$ on the old eigenspace and invert on the complement of the new cluster, where the distance to $\lambda$ is at least $h-\eta$. For equal ranks $\|(I-R)P\|=\|R-P\|$, by the singular values of the overlap matrix. The polar isometry from the old space to the new one moves unit vectors by at most $\sqrt2\delta$, since every singular value of the overlap is at least $\sqrt{1-\delta^2}$. Combine the isometries to a unitary $Z$. Pulling back by $Z$ makes all the named blocks invariant.

We check that the needed components of $\xi$ still induce isomorphisms. In a $QDL$ component flatten in the $Q$ slot to get a map $Q_i^*\to D_j\otimes L_{i+j}$. In the other two components use $U_i^*\to\ex^2 D_i$ and $J_i^*\to\ex^2 L_i$. The three reference maps are scalar multiples of unitaries with smallest singular value at least $\sqrt h$. To bound the change, pair with $x\wedge y$, where $x$ is a unit vector in the first slot of the flattening and $y$ a unit two-vector in the remaining indicated slots. The supports are orthogonal. The replacement of $\xi$ by $\tau_r$ in the transported pairing costs at most $\epsilon$. For the change from $Zx$ to $x$ use $\|C_{\tau_r}\|\le1/\sqrt r$. On the sum of the remaining at most two blocks the norm of $Z-I$ is at most $2\delta$, so the change in $y$ costs at most $4\delta$ in norm by telescoping the two factors. This bounds every flattening error by
\begin{equation}\label{eq:err}
          \epsilon+(\sqrt2+4)\delta/\sqrt r<\sqrt h .
\end{equation}
Indeed \eqref{eq:gap}--\eqref{eq:perturb} give $\delta<0.0054/\sqrt r$. Thus the maps from the pulled-back invariant are invertible intertwiners. Their polar parts give unitary equivalences
\begin{equation}\label{eq:iso}
 Q_i^*\simeq D_j\otimes L_{i+j},\qquad
 U_i^*\simeq\ex^2D_i,\qquad J_i^*\simeq\ex^2L_i .
\end{equation}

The first relation ties all copies together. Write $d_j,l_k$ for their $D,L$ characters. On a connected neighbourhood of the identity where none vanish,
\[
              d_j l_{i+j}=d_0 l_i \quad\text{for all } i,j .
\]
Taking the product over $i$ gives $(d_j/d_0)^r=1$. The ratio equals one at the identity and is continuous. Now all $l_k$ are equal there as well. Characters of finite-dimensional Lie group representations are real analytic, so connectedness gives equality everywhere. Character orthogonality yields equivalence of all copies of each type, including $Q,U,J$ by \eqref{eq:iso}. In appropriate unitary coordinates the action is precisely the restriction of \eqref{eq:W} via its $D,L$ blocks. The converse follows from the definition of the three unit wedges.
\end{proof}

\paragraph{The exact stabilizer of the test vector.}
The identity component of the stabilizer is $K_r$, since it contains $K_r$ and Proposition~\ref{prop:align} bounds its dimension. In fact the entire stabilizer in the specified frame is
\begin{equation}\label{eq:stabilizer}
                 K_r\times\mu_r,\qquad \mu_r=\{z\in\C:z^r=1\}.
\end{equation}
To see this, a unitary fixing $\tau_r$ preserves the individual spaces of Lemma~\ref{lem:rho}. Denote its matrices on $D_j,L_k$ by $A_j,B_k$. The identity tensors $t_{ij,i+j}$ force $A_j\otimes B_{i+j}=A_0\otimes B_i$ in the paired bases. Therefore $A_j=z_j A_0$ and $B_{i+j}=z_j^{-1}B_i$ with $|z_j|=1$. This forces $z_j=z^j$ for $z^r=1$. The remaining matrices are fixed by the three kinds of identity tensor in \eqref{eq:iso}. Explicitly the extra phases on $(Q_i,D_i,U_i,L_i,J_i)$ are $(z^i,z^i,z^{-2i},z^{-i},z^{2i})$. They fix each summand and commute with $K_r$, with trivial intersection by the zeroth copy. This calculation also explains why the cyclic arrangement ties different copies together.

\begin{lemma}[The cubic count]\label{lem:cubic}
One has $b_3(K_r)=b_3(G_r)=c_r$. If $H\subset K_r$ and $b_3(H)\le c_r$, then $D,L,D\otimes L$ are irreducible on $H$, and $\det D$ is nontrivial there.
\end{lemma}
\begin{proof}
The only charge-zero triples from \eqref{eq:list} are $QDL,DDU,LLJ$. They have one contraction each before inserting copy labels and all three are $K$-invariant. The first gives $r^3$. Each repeated pair has an alternating internal contraction, so its copy factor is symmetric. Thus the sum is
\begin{equation}\label{eq:third}
               r^3+2r\binom{r+1}{2}=c_r .
\end{equation}
Since the invariant spaces can only grow under restriction, equality holds on every occupation component. The $QDL$ space on a fixed triple of copies is $\End_H(D\otimes L)$, so its dimension one forces irreducibility, which also implies irreducibility of both factors. A trivial determinant would add $\ex^3D$ on one copy.
\end{proof}

\begin{lemma}[The two possible colour actions]\label{lem:types}
Under the two cubic tests in \eqref{eq:main}, the connected derived group, in $D,L$ coordinates, is conjugate to
\[
          \SU(3)\times\SU(2) \quad\hbox{or}\quad
          \SO(3)\times\SU(2).
\]
The connected centre acts on $D,L$ by scalar phases with infinitesimal coordinates $\alpha,\beta$, ranging in a nonzero rational subspace of $\R^2$ on which $\alpha$ does not vanish identically.
\end{lemma}
\begin{proof}
The centre acts by scalars by Lemma~\ref{lem:cubic}. A connected compact group is the product of its derived group and connected centre. Its derived group therefore acts irreducibly on the two blocks. A nontrivial irreducible doublet gives $\SU(2)$. A three-dimensional irreducible has just one active simple ideal, by tensor factorization. Its image in $\mathfrak{su}(3)$ has rank at most two. In rank one the irreducible triplet of $\mathfrak{su}(2)$ gives $\SO(3)$. In rank two the complexified algebra contains the diagonal Cartan and a selection of matrix units closed under reversal. The graph on three indices must be connected by irreducibility. Brackets then generate all matrix units. These arguments use only standard compact group representation theory \cite{FH}.

The two projections arise from different simple ideals unless both have type $A_1$ and the same ideal acts on both. In that event $3\otimes2$ decomposes as $4\oplus2$, contradicting Lemma~\ref{lem:cubic}. Thus the two images act independently. Closed connected subgroups of a torus have rational Lie spaces in periodic coordinates. The assertion about $\alpha$ follows from $\det D$.
\end{proof}

\section{The fourth count and its sharp gap}\label{sec:four}

A central weight $(a,b)$ denotes the linear form $a\alpha+b\beta$. The weights of $Q,D,U,L,J$ in this notation are
\begin{equation}\label{eq:weight}
       (-1,-1),\quad (1,0),\quad (-2,0),\quad (0,1),\quad (0,-2).
\end{equation}
For a nonzero weight write $[a,b]$ for its primitive direction up to sign, taking the first nonzero entry positive. A word contributes only if its weight vanishes on the connected centre. For a one-dimensional centre just one primitive direction can do so. No word of length four has weight $(0,0)$. Indeed if the occupation numbers are $q,d,u,l,j$, zero weight gives $d=q+2u$, $l=q+2j$, and the length is a multiple of three. A two-dimensional centre therefore gives fourth count zero.

\begin{lemma}[Fourth counts by central relation]\label{lem:table}
For the two derived groups of Lemma~\ref{lem:types}, the possible nonzero contributions in degree four from directions other than $[1,0]$ are as follows. A dash denotes zero.
\begin{center}
\small\upshape
\begin{tabular}{@{}ccc@{}}
\toprule
Direction & $\SU(3)$ colour & $\SO(3)$ colour\\
\midrule
$[3,2]$ & $p_r$ & $p_r+r^3(r+1)/2$\\
$[0,1]$ & $r(19r^3+2r^2-3r-2)/8$ & $r(21r^3+2r^2-5r-2)/8$\\
$[3,1]$ & $r^2(r+1)(4r-1)/6$ & $r^2(r+1)(11r-5)/12$\\
$[3,-2]$ & $r^2(r+1)(r+2)/6$ & $r^2(r+1)(r+2)/6$\\
$[1,1]$ & --- & $r^2(5r^2-4r+3)/4$\\
$[1,4]$ & --- & $r^3(r-1)$\\
$[1,3]$ & --- & $r^2(r^2-1)/4$\\
$[1,-2]$ & --- & $r^2(3r^2+1)/4$\\
$[2,-1]$ & --- & $r^2(r^2-1)/4$\\
\bottomrule
\end{tabular}
\end{center}
The cubic tests exclude $[0,1]$ when $r\ge3$.
\end{lemma}

\begin{proof}
Here are explicit counting rules and the word list to verify the entries. Use the direct-sum rule for exterior powers. At fixed occupation numbers let $\Sigma$ be the product of the symmetric groups permuting identical letters, and $c(\pi)$ the total number of cycles, including fixed slots. A word contributes
\begin{equation}\label{eq:perms}
  \frac1{|\Sigma|}\sum_{\pi\in\Sigma}
      \sgn(\pi)\,r^{c(\pi)}\, t_C(\pi)t_L(\pi).
\end{equation}
This is the trace of antisymmetrization on the derived singlets and the copy spaces. In $t_C$ keep just the colour slots $Q,D,U$ and in $t_L$ keep $Q,L$. Deleting whole letter types is legitimate since $\pi$ preserves each type. The letter $Q$ occurs in both traces.

The empty trace is one. One active slot gives zero. For the weak doublets, odd counts vanish, a pair gives the sign and four slots give the trace on the two-dimensional space of contractions. In cycle types $1^4,21^2,2^2,31,4$ this trace is $2,0,2,-1,0$. Indeed the three products of paired alternating forms have one alternating relation and span by the decomposition $2\otimes2=1\oplus3$. Equivalently subtract one from the number of fixed pair partitions. For orthogonal colour a pair gives one, a triple the sign, and four give the number of fixed pair partitions, since the three metric contractions are independent and $3\otimes3=1\oplus3\oplus5$. For special unitary colour a pair must be opposite, a triple must be all of one orientation and gives the sign, and four must be two of each orientation. In the last case count the fixed bijections between opposite slots. These rules follow from the evaluation pairing, the volume tensor and $3\otimes3=\ex^23\oplus\Sym^23$ with irreducible summands. In these decomposition rules numbers refer to the corresponding representations, with duals understood.

For clarity the following are all words surviving the weak and orthogonal colour rules away from $[1,0]$. The first column of words also survives special unitary colour before the copy factors are applied.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Direction & Both colour groups & Additional for orthogonal colour\\
\midrule
$[3,2]$ & $QQQL, QQDU, QLUJ, DUUJ$ & ---\\
$[0,1]$ & $QQDD,QDLJ,DDUJ,LLJJ,LLLL,JJJJ$ & ---\\
$[3,1]$ & $QQUU, UUUJ$ & ---\\
$[3,-2]$ & $DDDJ$ & ---\\
$[1,1]$ & --- & $QQQQ,QQUJ,UUJJ,DDLL$\\
$[1,4]$ & --- & $QQDJ,DUJJ$\\
$[1,3]$ & --- & $QQJJ$\\
$[1,-2]$ & --- & $DDJJ,DLLU$\\
$[2,-1]$ & --- & $LLUU$\\
\bottomrule
\end{tabular}
\end{center}
To obtain the list take $q+l=0,2,4$, distribute the remaining slots among $D,U,J$, discard a single colour slot and use \eqref{eq:weight}. For special unitary colour impose $d+u-q=0\bmod 3$. For the first row of the table the special unitary contributions in the order shown are
\[
         r^2(r^2-1)/3,\quad r^4,\quad r^4,\quad r^3(r+1)/2 .
\]
Only $QQDU$ changes for orthogonal colour. The identity and transposition on the $Q$ slots in \eqref{eq:perms} now give $(3r^4+r^3)/2$. As another check, the $[0,1]$ row in the special unitary case sums
\[
 \tfrac12 r^2(r^2-1)+r^4+\tfrac12r^3(r+1)
   +\tfrac14r^2(r^2-1)+\tfrac1{12}r^2(r^2-1)+\binom r4 .
\]
The change is $r^2(r^2-1)/4$ from $QQDD$. The same trace formula on the shorter rows gives the remaining entries. Finally, $[0,1]$ would make $JJJ$ invariant for three distinct copies. This would increase the cubic count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:align} and Lemmas~\ref{lem:cubic}--\ref{lem:types} reduce the problem to the table. Direction $[1,0]$ would make $\det D$ trivial. With $[3,2]$ and special unitary colour the Lie algebra is precisely that of $G_r$, and connectedness gives equality. The orthogonal alternative in that row has excess $r^3(r+1)/2$. For $r\ge3$ all remaining permitted rows are bounded by $3r^4/2$, and
\[
        p_r-3r^4/2-r^3(r+1)/2=r^2(5r^2-2)/6>0 .
\]
For $r=1,2$ direct substitution shows that the nearest wrong counts are respectively $2$ or $4$, and $41$. The latter is obtained with orthogonal colour and $\beta=0$. Indeed the only additional weak and colour singlet triple of weight zero then possible beyond \eqref{eq:third} is $JJJ$, which vanishes on two copies. To check this last assertion, $\alpha$ neutrality alone requires $d=q+2u$. With three letters this gives $QQ$ impossible, $QDL$ by weak parity, $DDU$, or only $L,J$. In the last case only $LLJ,JJJ$ remain.

For all $r$ the orthogonal alternative with $[3,2]$ has the same cubic space by \eqref{eq:third} and the charge rule. All these examples are connected subgroups of $K_r$ and hence have zero residual. This proves both directions and sharpness.
\end{proof}

\subsection{Exactly what degree three leaves open}\label{sec:lower}

\begin{theorem}[Two images at degree three]\label{thm:two}
Up to one unitary on $V_r$, exactly two compact connected images have the same embedded mixed singlet spaces as $G_r$ through degree three. They are $G_r$ and its subgroup obtained by restricting $g_3$ to $\SO(3)$ in \eqref{eq:list}. Thus order four is optimal even for the full embedded mixed data.
\end{theorem}
\begin{proof}
To see the equality of embedded spaces, a central-neutral word in the letters of \eqref{eq:list} and their duals has colour triality zero, since the charge reduces to triality modulo three. With at most three coloured slots this allows no colour slots, one opposite pair, or three of the same orientation. In each case the two groups fix exactly the same subspace in the colour slots, spanned when applicable by the pairing or the volume. The weak action is unchanged.

Conversely equality of the spaces includes equality of the exterior-cubic subspaces, so the two cubic tests apply. To retain the original alignment, apply the proof of Proposition~\ref{prop:align} with $\epsilon=0$. The five kinds of spaces are invariant in the given frame and \eqref{eq:iso} holds on them. In addition the mixed word $QUL^*$ has a nonzero invariant in the given frame. Its central weight is $(-3,-2)$, so $3\alpha+2\beta=0$. Lemma~\ref{lem:types} now gives exactly the two images. The first row of Lemma~\ref{lem:table} separates them.
\end{proof}

Thus even imposing every cubic relation in a fixed laboratory cannot decide between complex and real colour here. Conversely, the fourth exterior space by itself does not suffice either. Enlarge $G_r$ by the circle with weights $(0,1,-1,0,1)$ on $(Q,D,U,L,J)$. Each of the four words in the first row remains neutral. The entire exterior fourth fixed space stays the same although the connected centre has grown.

\subsection{Removing one test, and the role of multiplicity}\label{sec:foils}

Each of the three requirements in Theorem~\ref{thm:main} is needed for every $r$. For the fourth use the orthogonal rival. We construct alternatives for the other two, even imposing $b_1=b_2=0$.

\paragraph{Both counts without the vector.}
Take independent circle characters $a,b,c,d,e,f,g$. Give $a,b,-a-b$ the multiplicities $r,r,2r+1$. Put
\[
 m=\begin{cases}r/3&3\mid r,\\r&3\nmid r,\end{cases}
 \quad N=p_r/(rm),\qquad
 x=\begin{cases}3r&3\mid r,\\2r&3\nmid r,\end{cases}
 \quad y=\lfloor N/x\rfloor,\quad z=N-xy .
\]
Here $N$ is integral by reduction modulo two and three in \eqref{eq:counts}, and $N\le x^2$ by substitution. Give $c,d,e,-c-d-e,f,-c-d-f$ multiplicities $r,m,x,y,z,1$. Fill the rest with $g$, omitting any zero multiplicity. There is room since $4r+1+r+m+3x\le15r$. A positive neutral word through degree four must use the entire first triple or one of the two quartets with $c,d$. Hence $b_3=r^2(2r+1)$ and $b_4=rm(xy+z)=p_r$. This image is Abelian.

\paragraph{The vector and the fourth count without the cubic count.}
Restrict $K$ to the image of $\SU(2)\times\UU(1)$ acting on $D$ by three characters $-10,30,-6$ and on $L$ by the doublet of weight $9$. This subgroup fixes $\tau_r$. To count, denote the seven simple-factor singlets and four doublets on $W$ by
\[
\begin{array}{c|rrrrrrr|rrrr}
 & A&B&C&U'&V'&W'&J&L&X&Y&Z\\ \hline
 &-10&30&-6&-20&16&-24&-18&9&1&-39&-3 .
\end{array}
\]
The cubic words $ABU',ACV',ALX,BCW',BLY,CLZ,JLL$ give $6r^3+r\binom{r+1}2>c_r$. For quartics, zero charge and an even number of doublets give precisely
\[
 AAAB,\quad AV'ZZ,\quad BCCJ,\quad BW'ZZ,\quad V'JXX,\quad LZZZ,\quad XXXZ .
\]
A triple of identical doublet types has doublet multiplicity $r\binom r2-\binom r3=r(r^2-1)/3$ in its exterior cube by subtracting weight three from weight one. The count is therefore
\[
 r\binom r3+3r^2\binom{r+1}2+r^2\binom r2+2r^2(r^2-1)/3=p_r .
\]

\begin{proposition}[A limitation on any single vector]\label{prop:lim}
For each unit $w\in(\ex^3 V_r)^{G_r}$ there is a wrong compact connected image $H$ with $b_3(H)\le c_r$, $b_4(H)=p_r$ and $\|(I-P_3(H))w\|\le\sqrt{2/r}$.
\end{proposition}
\begin{proof}
Every invariant triple uses at most two $D$ slots. Some copy of $D$ has expected occupation at most $2/r$. Replace this triplet by an extra $J$ and two singlets of the simple factors with weights $100,-94$. Use the same covering group. The component with no occupation of the replaced triplet stays fixed. The squared norm of the complementary component is bounded by that copy's expected occupation.

For multiplicities $(q,d,u,l,j)$ of the original five letters the two counts are
\begin{align*}
 &qdl+\binom{d+1}2 u+\binom{l+1}2 j,\\
 &q(q^2-1)l/3+q^2du+qulj+d\binom{u+1}2 j .
\end{align*}
These follow from \eqref{eq:third} and \eqref{eq:perms} with separate copy dimensions. Changing $d$ to $r-1$ and $j$ to $r+1$ from uniform $r$ subtracts $(3r^2-r)/2$ and $r(r+1)/2$, respectively. Neither new weight can occur alone with up to three old slots. Together they sum to six, adding just the quartic with $LL$, of dimension $r(r+1)/2$. Thus the two rank conditions hold and the strict drop in $b_3$ certifies inequivalence.
\end{proof}

In particular a uniform positive error margin as $r\to\infty$ is impossible for this one-vector test with the stated one-sided cubic bound. There remains a gap between the sufficient $r^{-2}$ tolerance and this obstruction of order $r^{-1/2}$.

\section{A test with scalar tensor counts}\label{sec:scalar}

The preceding theorem allows an arbitrary decomposition of the unknown action, but matching a prescribed vector can be costly. We now trade this measurement for information about the algebra $\mathcal A=\End_H V$ and a few integer counts. This section is logically independent of the one-tensor proof. It uses a finite calculation given in Appendix~\ref{sec:appendix}.

Assume $\dim V=15r$ as before. Let $z$ be the dimension of the centre of $\mathcal A$, and $a$ the maximum number of mutually orthogonal nonzero projections in $\mathcal A$. Require
\begin{equation}\label{eq:comm}
           z\le5,\qquad a\ge5r,\qquad \dim\mathcal A\le 5r^2 .
\end{equation}
These are properties of the algebra including multiplication. The last uses $m_{11}$ directly. Indeed, if the multiplicities of distinct full irreducibles are $r_i$, Schur's lemma gives $\mathcal A\simeq\bigoplus_{i=1}^z\operatorname{Mat}_{r_i}(\C)$ and $a=\sum_i r_i$. Thus
\[
       25r^2\le a^2\le z\dim\mathcal A\le25r^2 .
\]
Equality is equivalent to five inequivalent irreducibles of common multiplicity $r$. Their individual degrees, simple supports and charges have not been specified. Write $R_{ab}=m_{ab}/r^{a+b}$, the integer counts for one instance of each type.

\begin{theorem}[Scalar identification, finite enumeration]\label{thm:scalar}
For a compact connected image satisfying \eqref{eq:comm}, impose
\begin{equation}\label{eq:low}
            R_{20}=0,\qquad R_{30}=12,\qquad R_{21}=5 .
\end{equation}
Then the connected centre is a circle. The image is conjugate to $G_r$ if and only if
\begin{equation}\label{eq:sum}
                      R_{40}+R_{31}+R_{22}=162 .
\end{equation}
The exact gap to a wrong sum is six. The target triple is $(68,7,87)$. Any two of these three individual counts suffice. The minimum distances for wrong images in the maximum norm on pairs $(40,31),(40,22),(31,22)$ are respectively $4,8,8$. No individual entry of the triple suffices.
\end{theorem}
\begin{proof}
We give the reduction to finite arithmetic here and all enumeration rules below. Remove the common copy factor and order the five degrees decreasingly. They sum to $15$. The derived representations are irreducible because the centre acts by scalars. There are finitely many assignments of simple supports and highest weights in this budget. Central weights have no such size bound.

For each assignment form a nonnegative integer table $P_{ab}(x)$ as follows. An ordered word with $a$ positive and $b$ dual slots on the five types gives a signed count vector in $\Z^5$. Divide a nonzero vector by its gcd and choose sign so its first nonzero entry is positive. Leave zero unchanged. At the resulting $x$ add the dimension of the derived singlets of this word. A connected centre acts through a real Lie subspace in five phase coordinates. If $B$ denotes the rational space of relations annihilating it, then
\begin{equation}\label{eq:span}
                R_{ab}=V_{ab}(B):=\sum_{x\in B}P_{ab}(x).
\end{equation}
Primitivization uses connectedness. Forbid every vector of the support of $P_{20}$ and every nonzero vector of the support of $P_{11}$. These exclusions express the first equation of \eqref{eq:low} and full inequivalence.

Under \eqref{eq:comm} and \eqref{eq:low} a zero-dimensional centre is impossible. In that case every type must be non-self-dual by $R_{20}=0$. Each has degree at least three, so all are triplets. They must be defining triplets or duals on distinct $\SU(3)$ factors since neither a repeated type nor an opposite pair is allowed. This gives just five cubic volume tensors, contradicting $R_{30}=12$. Thus $\dim B\le4$.

Enumerate the spans of the contributing $30$ words, followed by those from $21$, rejecting the forbidden vectors. Inclusion of a new independent contributing vector increases the count strictly. Every solution occurs because a basis of the contributing vectors can be chosen in this order. The integer calculation of Appendix~\ref{sec:appendix} gives $1536$ ordered records after \eqref{eq:low}. Every resulting span has dimension four. Consequently the span already equals $B$, with no further continuous choice or untested central relation. Conversely each surviving record gives a group by taking the assigned simple actions and the circle perpendicular to the span. The forbidden vectors guarantee that the five types remain inequivalent and obey $R_{20}=0$.

There are $129$ different triples of fourth counts. Testing \eqref{eq:sum} leaves precisely the two orders of the triplets in \eqref{eq:list}. Their derived actions are the indicated tensor product, two colour antitriplets, the weak doublet and the trivial type. The perpendicular line is generated by $(1,2,-4,-3,6)$ or its transposition in the triplet slots. Exponentiation gives \eqref{eq:G}. The minima in the statement are over the remaining $128$ triples. The computation counts ordered presentations and does not assert that all these presentations are inequivalent.
\end{proof}

The following independent examples explain the need for more than any one component. In the first three rows take two copies of the $(3,2)$ representation of $\SU(2)\times\SU(2)$ and three singlets, using the five respective charges in the middle column. In the last row use the irreducibles of one $\SU(2)$ of the indicated dimensions. In each case take the image after adjoining the charge circle and repeating the entire list $r$ times.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Derived degrees & Central charges & $(R_{40},R_{31},R_{22})$\\
\midrule
$(6,6,1,1,1)$ & $(-1,3,-6,-2,4)$ & $(72,7,95)$\\
$(6,6,1,1,1)$ & $(1,3,-6,-4,2)$ & $(40,21,87)$\\
$(6,6,1,1,1)$ & $(3,-1,-2,-4,6)$ & $(52,21,83)$\\
$(4,4,3,3,1)$ & $(3,-1,-2,-4,6)$ & $(68,45,115)$\\
\bottomrule
\end{tabular}
\end{center}
All satisfy \eqref{eq:low}. For instance in the first row the only neutral pure triples with derived singlets are the first, second and fourth letters together, two of the second with the third, and two of the fourth with the fifth. Their orders give $6+3+3=12$. The values can be checked by the elementary rule $a\otimes b=|a-b|+1,|a-b|+3,\ldots,a+b-1$ for the constituent dimensions of $\SU(2)$. The third row attains the sum gap. The first attains all three pair gaps.

\subsection{Replacing the commutant by character measurements}

It is possible to avoid even the algebra measurement if one can evaluate an unnormalized complex trace on products of independently sampled group elements. Reusing the same elements in different traces is essential. In this subsection write $[a,b]=aba^{-1}b^{-1}$ and use independent normalized Haar variables for distinct letters in each expectation. Define
\begin{align}
 M_1&=\mathbb E\,\chi([a,b][c,d]),\nonumber\\
 M_3&=\mathbb E\,\chi(x)\chi(y)\overline{\chi(xy[a,b])},\nonumber\\
 M_5&=\mathbb E\,\chi(x)\chi(y)\chi(z)\chi(t)
                    \overline{\chi(xyzt)} .
 \label{eq:words}
\end{align}

\begin{proposition}[Multiplicity from traces]\label{prop:trace}
Given $\dim V=15r$, condition \eqref{eq:comm} is equivalent to
\begin{equation}\label{eq:defect}
             m_{11}=5r^2,\qquad F_r=M_5-2r^2M_3+r^4M_1=0 .
\end{equation}
Whenever $F_r\ne0$, it is at least $(15r)^{-3}$. Consequently the characterization by \eqref{eq:defect}, \eqref{eq:low} and \eqref{eq:sum} uses only scalar traces and no candidate decomposition.
\end{proposition}
\begin{proof}
For an irreducible $\pi_i$ of degree $d_i$ and multiplicity $r_i$, Schur orthogonality gives
\[
 \mathbb E\,\chi(x)\pi_i(x)^*=(r_i/d_i)I,\qquad
 \mathbb E\,\pi_i([a,b])=I/d_i^2 .
\]
For the second identity integrate the conjugation by $a$ first, obtaining $\chi_i(b)I/d_i$ before multiplying by $\pi_i(b)^*$. This is the compact-group commutator formula of Frobenius, as used for instance in \cite{MP}. Expanding the trace on the longest word in each expectation and integrating the independent variables yields $M_j=\sum_i r_i^j/d_i^3$ for $j=1,3,5$. Hence
\begin{equation}\label{eq:squares}
             F_r=\sum_i\frac{r_i(r_i^2-r^2)^2}{d_i^3}.
\end{equation}
A nonzero summand is at least $(15r)^{-3}$. Vanishing means all multiplicities are $r$, and $m_{11}=\sum_i r_i^2$ counts the types with this normalization.
\end{proof}

Each experiment in \eqref{eq:words} has total word length eight across its factors. Each independent variable occurs only twice. These data differ from the single-element moments in \eqref{eq:mixed}. In particular the scalar version with \eqref{eq:defect} does not assert a total word length of four. With absolute errors at most $\delta$ in the three real parts the defect error is at most $(1+r^2)^2\delta$. An error strictly less than half the indicated positive gap permits an unambiguous threshold decision. After verifying the multiplicities, the lower counts can be rounded in their integer normalization. The quartic sum in \eqref{eq:sum} can tolerate error strictly below three by a midpoint test.

\section{What finite mixed singlets determine in general}\label{sec:general}

We turn to arbitrary $H\subset\UU(V)$ compact and connected. In this section compare the \emph{embedded} spaces $\cI_{ab}$ simultaneously, for $a+b\le k$. Choose a common frame for all tensor degrees. A change of frame conjugates every group below. Put $D_H=[H,H]$, the connected semisimple derived group. This notation is independent of the three-dimensional space $D$ above.

\subsection{The semisimple part}

Let $K^{(k)}$ denote the pointwise unitary stabilizer of all the supplied tensors. It can be found infinitesimally by linear equations on skew-Hermitian matrices, acting in each slot. The following observation is a consequence of \cite[Theorem~16]{ZZ}, applied to the inclusion $H\subset(K^{(k)})^0$. The tensor-square commutants coincide since they occur among the supplied tensors. We include a direct proof to specify exactly what is reconstructed.

\begin{lemma}[Fourth-order recovery]\label{lem:derived}
For $k\ge4$ the derived Lie algebra of $K^{(k)}$ is $\sD=[\sH,\sH]$, where $\sH=\Lie H$. All connected groups with the same data have the same derived subgroup in the chosen frame.
\end{lemma}
\begin{proof}
The complex span of $\sD$ in $\End V$ is $H$-invariant under conjugation. Its Hilbert--Schmidt orthogonal projector belongs to $\End_H(\End V)$, a rearrangement of $\cI_{22}$. Thus $K^{(k)}$ normalizes the complex span and, by intersecting with the skew-Hermitian matrices, $\sD$ itself. Write $\mathfrak k=\Lie K^{(k)}$. For $X\in\mathfrak k$ subtract its orthogonal projection onto $\sD$ using the invariant trace form. The remainder $Y$ still normalizes $\sD$. Its bracket with $\sD$ is also orthogonal to $\sD$ by invariance, so it centralizes $\sD$.

Every element of $\mathfrak k$ commutes with $\mathcal A=\End_H V$ by the $(1,1)$ data, hence also with the centre of $\sH$, whose matrices belong to $\mathcal A$. Thus $Y$ commutes with all of $\sH$. Connectedness puts $Y$ in $\mathcal A$, and $Y$ is central in $\mathfrak k$. Since $\sD\subset\mathfrak k$ is perfect, $[\mathfrak k,\mathfrak k]=\sD$. The connected subgroup with this Lie algebra is unique. The argument applies to each group giving the data.
\end{proof}

\subsection{A description of all central alternatives}

Take the isotypic decomposition read from the algebra $\mathcal A$ and its action,
\begin{equation}\label{eq:blocks}
          V=\bigoplus_{i=1}^s E_i\otimes\C^{r_i},\qquad
          \mathcal A=\bigoplus_i I_{E_i}\otimes\operatorname{Mat}_{r_i}(\C).
\end{equation}
The central phase torus $(\UU(1))^s$ acts by scalars on these blocks. The connected centre of $H$ is a subtorus. For a rational subspace $T\subset\R^s$ let $Z(T)$ be the closed connected torus obtained by exponentiating $\ii T$ in these coordinates. Rational means spanned by integer vectors.

For each word in $E_i,E_i^*$ of length at most $k$ admitting a $D_H$-singlet, form its signed multiplicity vector $x\in\Z^s$. The multiplicity factors in \eqref{eq:blocks} are spectators. Put $x$ in $N_k$ if the corresponding block of the data contains the derived singlets, and in $F_k$ if that block has no singlets. These are the only possibilities because each word has a single central character. Include the zero relation if it occurs. Define
\begin{equation}\label{eq:relation}
             L_k=(\Span_{\R} N_k)^\perp\subset\R^s .
\end{equation}

\begin{theorem}[All images at a fixed degree]\label{thm:fibre}
For $k\ge4$ the complete list of connected compact images in the given frame with the same embedded data through degree $k$ is
\begin{equation}\label{eq:family}
 D_H Z(T),\qquad
 T\text{ rational},\quad T\subset L_k,\quad
              T\not\subset x^\perp\quad\text{for each }x\in F_k .
\end{equation}
There is a unique image up to conjugacy precisely when
\begin{equation}\label{eq:criterion}
 L_k=0\qquad\text{or}\qquad
                 \dim L_k=1\ \text{ and }\ F_k\ne\varnothing .
\end{equation}
In particular, some finite degree identifies $H$ among connected compact images if and only if $\dim Z(H)^0\le1$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:derived} fixes the derived action. The centre of any competing connected group acts through the centre of the same commutant, hence through the indicated scalar torus. A word with vector $x$ is neutral for $Z(T)$ exactly when $T\subset x^\perp$. This proves necessity. Conversely $D_H Z(T)$ is compact and connected, and the two conditions decide every derived singlet in each block. Orthogonal direct sum gives the original subspaces, including the commutant itself. The projections onto the isotypic blocks commute with all these groups. In particular, separate terms of a tensor cannot compensate for a nontrivial scalar character by cancellation in other blocks.

The largest allowed $T$ is $L_k$ since actual data are assumed. If $\dim L_k\ge2$, there is a rational line in $L_k$ avoiding the finitely many proper hyperplanes cut out by $F_k$. This follows from density of rational points in a rational vector space. The line and $L_k$ give different group dimensions, because the semisimple Lie algebra intersects the phase algebra trivially. For a line $L_k$ the only smaller subspace is zero, which is allowed exactly when $F_k$ is empty. This proves \eqref{eq:criterion}.

Let $T_0$ be the true central space and $d_i=\dim E_i$. For each $i$, the determinant word $\ex^{d_i}E_i$ is a derived singlet of weight $d_i e_i$ in the tensor power, where $e_i$ now denotes a coordinate vector. Products and duals realize every vector in $\bigoplus_i d_i\Z e_i$. This lattice meets $T_0^\perp$ in full rank there. A basis of this intersection uses only finitely many slots, so eventually $L_k=T_0$. If $T_0\ne0$, at least one determinant is nonneutral and makes $F_k$ nonempty. If $\dim T_0\ge2$, every $L_k$ has dimension at least two. These facts prove the last assertion.
\end{proof}

For a semisimple image, $k=\max(4,\max_i d_i)$ suffices. For a circle, let the primitive integer direction be $y$, and fix $p$ with $y_p\ne0$. Write $a_i=d_i y_i$. With the determinant in block $p$ as a nonneutral test, it suffices to test mixed determinant words of lengths
\begin{equation}\label{eq:detbound}
       \frac{d_i|a_p|+d_p|a_i|}{\gcd(|a_i|,|a_p|)},\qquad i\ne p ,
\end{equation}
in addition to degree four and $d_p$. Indeed the relations $a_p d_i e_i-a_i d_p e_p$, after division by the gcd, span $y^\perp$. The bound need not be minimal. Formula \eqref{eq:criterion} tests minimality at each $k\ge4$. No dimension-only cutoff works even for circles. On $\C^2$ the weights $(1,N)$ require length $N+1$ to see a nonzero relation, since every such relation is a multiple of $(N,-1)$.

The qualitative finite-identification statement also has a topological explanation. Finite defining tensors \cite{Schrijver} first put competing groups inside the target. Any sequence of such subgroups matching ever more mixed tensors must converge to the target in the Hausdorff topology. Indeed on a convergent subsequence the Haar probabilities converge to Haar probability of the limit, by compactness and translation invariance. All matrix coefficients of mixed powers then have the target integrals. They form a dense algebra by Stone--Weierstrass, forcing the limit to be the target. By \cite[Proposition~9.9]{BBG} the approaching subgroups eventually contain the derived group. A connected proper subgroup of a circle cannot approach the circle. By contrast one can wind circles through higher tori. The fixed-degree description \eqref{eq:family} specifies all alternatives before taking a limit.

\subsection{The size of an invisible subtorus}

Fix integral coordinates on the actual central torus of rank $b$. A connected subtorus $S$ of dimension $a$ has an annihilator lattice
\[
       \Lambda_S=\{\lambda\in\Z^b:\lambda|_S=1\}
\]
in character notation. Its height $H(S)$ is the Euclidean covolume of this lattice in its real span. Changing the fixed integral basis changes bounds by constant factors. For a primitive circle of direction $v$, $H(S)=\|v\|_2$. Indeed a basis of the kernel lattice of $v^\top$ together with a vector of dot product one with $v$ has unit volume and final altitude $1/\|v\|_2$.

\begin{theorem}[Sharp growth for lower central rank]\label{thm:height}
Fix $1\le a<b$. Among $a$-dimensional subtori $S$ of the actual centre for which $D_H S$ and $H$ have identical embedded mixed singlets through degree $k$,
\begin{equation}\label{eq:height}
                   \min_S H(S)\asymp_H k^{\,b-a}\qquad (k\to\infty)
\end{equation}
in the chosen coordinates. For sufficiently large $k$ these exhaust the alternatives of central dimension $a$ in the given frame.
\end{theorem}
\begin{proof}
Put $m=b-a$. By faithfulness the block characters span the real dual of the centre. Choose $b$ independent determinant characters. Their integer span contains $c\Z^b$ for a fixed $c>0$, by the adjugate formula. Thus $c\lambda$ is realized by a product of determinants and their duals of length at most $C\|\lambda\|_2$ for a constant $C$ independent of $\lambda$. For nonzero $\lambda\in\Lambda_S$ this product would add a singlet for $D_H S$. Hence the shortest nonzero vector exceeds $k/C$. A ball of radius $k/(2C)$ in the lattice span embeds up to its boundary in the quotient by $\Lambda_S$, giving the lower bound by its $m$-volume.

For the upper bound let $B\ge1$ bound the absolute coordinates of every single-block character. Take an integer $M>Bk+1$. Use the circle of direction $(1,M,\ldots,M^m)$ on the first $m+1$ coordinates and all the remaining $a-1$ circles. Any word of length at most $k$ has coordinates bounded by $Bk$. Vanishing on this subtorus forces the last $a-1$ coordinates to be zero. Successive reductions modulo $M$ force the first $m+1$ to be zero also. The subtorus thus passes every comparison. Its height is $(1+M^2+\cdots+M^{2m})^{1/2}$ by the circle formula. Take $M=\lfloor Bk\rfloor+2$. A minimum exists since squared covolumes of integer lattices are positive integers. Finally $L_k=T_0$ for large $k$ by the proof of Theorem~\ref{thm:fibre}, so every remaining alternative of the prescribed dimension arises in this way.
\end{proof}

This calculation uses the length of arbitrary tensor words. For a product of special unitary factors with a phase subgroup, comparing balanced powers against the full unitary product leads to short determinant relations with a further balance equation, as in \cite[Theorem~1]{LHM} and \cite[Theorem~2]{MSSY}. For general derived actions there are also short relations from contractions other than determinants. The words used in Section~\ref{sec:cubic} are examples.

Connectedness of the competitors cannot be dropped. For instance replace the circle in the covering description of $G_r$ by the group of $N$th roots of unity. If $N>6k$, every word of length at most $k$ has absolute weight less than $N$ and the resulting subgroup passes all tests at that degree. The finite-image part can therefore conceal a missing continuous factor. Related isolation questions for unrestricted compact subgroups and for full dimension data are treated in \cite{BBG,AYY}.

\section{Reading the tensor data}\label{sec:apparatus}

The algebraic data specify different operations. We give an ideal realization of the exterior counts and quantify the assumptions needed to read the tensor. This separates an inverse theorem from a model for producing its data.

\subsection{A directed fermion transfer}

At two ports take fermion creation operators $p_i^\dagger,h_j^\dagger$ with a common empty state $o$ and the canonical anticommutation relations. The second port uses the dual basis. On a link with variable $g\in H$ define
\begin{equation}\label{eq:transfer}
 T(g)=\sum_{i,j}p_i^\dagger g_{ij}h_j^\dagger,\qquad C_m(g)=T(g)^m/m! .
\end{equation}
On $L^2(H)$ let $P_{\rm c}$ project onto constants and start with the constant unit function. Order all first-port creators before second-port creators. Anticommutation gives
\begin{equation}\label{eq:minors}
 C_m(g)o=(-1)^{m(m-1)/2}\sum_{|I|=|J|=m}
           \det(g_{I,J})\,p_I^\dagger h_J^\dagger o .
\end{equation}
Indeed repeated rows or columns vanish, permutations within the column set give the determinant signs and the common permutations of pairs give $m!$. Thus the projected coefficient matrix is $P_m(H)$ up to the indicated sign. Orthogonality of occupation states gives
\begin{equation}\label{eq:countop}
 \|P_{\rm c} C_m o\|^2=\|P_m(H)\|_{\rm HS}^2=b_m(H),\qquad
 \|C_m o\|^2=\binom{\dim V}m .
\end{equation}
This gives $b_m/\binom{\dim V}m$ as a conditional constant-link probability on a normalized transfer. It extends the $m=3$ compression of \cite[Vol.~13, S08, P82]{RD}. It requires coherent averaging before taking the squared norm. Measuring separately at each $g$ and averaging the total probabilities gives the second expression in \eqref{eq:countop}, independent of the group.

For a chosen unit vector $w\in\ex^3 V$, contraction of the second port with its dual copy gives squared output norm $\|P_3w\|^2$ in the unnormalized convention. Hence the residual squared is $1-\|P_3w\|^2$. This requires a calibrated coherent comparison to the chosen tensor. A port that can only sum over all directions supplies the count. It need not be able to prepare or resolve a charged direction. With gauge constraints one would need a compensating reference and the corresponding operations on the physical Hilbert space. The raw hopping ambiguity of \cite[Vol.~13, S08, P81]{RD} is one reason this distinction matters.

\subsection{Imperfect projections and sampling}

If a reconstructed matrix $\widetilde P$ satisfies $\|\widetilde P-P_3\|\le\eta$, replacing $P_3$ by $\widetilde P$ in \eqref{eq:distance} changes the minimum by at most $\eta$ by the reverse triangle inequality in each frame. Given the two rank conditions, true residuals are zero or greater than $\epsilon_r=1/(100000r^2)$. Thus $\eta<\epsilon_r/2$ and threshold $\epsilon_r/2$ suffice, with any fitting error counted in the same budget. In a single frame a sufficiently small certified residual proves acceptance. Failure in one frame need not prove rejection. If only the squared residual is measured, the corresponding half gap is $\epsilon_r^2/2$.

There is a finite, though potentially very expensive, way to accommodate unknown alignment. An operator-norm $\delta$-net of $\UU(n)$, $n=15r$, can be chosen with at most $(1+2/\delta)^{2n^2}$ elements. Take a maximal separated subset and compare the volumes of the disjoint open ambient balls of radius $\delta/2$ with the ball of radius $1+\delta/2$. Telescoping the three tensor factors gives $\|\ex^3 Z-\ex^3 Z'\|\le3\|Z-Z'\|$. Minimization over the net adds at most $3\delta$ to the exact minimum. The preceding residual threshold is therefore valid if $\eta+3\delta<\epsilon_r/2$. This bound concerns precision and finiteness. It offers no efficient search in high dimension.

For rank measurements let $N_m=\binom{15r}m$. In the ideal binary protocol \eqref{eq:countop}, Hoeffding's bound \cite{Hoeffding} and a union bound show that
\begin{equation}\label{eq:trials}
 n_m>\frac{N_m^2}{2d_m^2}\log(4/\alpha),\qquad
                       d_3=1/2,\quad d_4=\Delta_r/2 ,
\end{equation}
independent trials at each order suffice for both rank errors to be below $d_m$ with probability at least $1-\alpha$, $0<\alpha<1$. One first accepts the rounded cubic bound and then uses the midpoint between $p_r$ and the closest competing count, with the vector test in force. For systematic errors the available statistical tolerances have to be reduced accordingly. At $r=3$, $N_3=14190$ and $N_4=148995$. These estimates are conservative and can be large. They assume successful preparation, a correct projection and independent trials. No such estimates follow for a dynamical experiment without a separate approximation bound.

\section{Discussion}

The inverse problems have different resource requirements. The tensor $\tau_r$ specifies the contractions of a candidate in a model frame. A nearby invariant provides its own one-particle decomposition. The tested group need not preserve the trial blocks. The scalar alternative uses multiplicity data. With \eqref{eq:words} these too can be tested without assigning a colour or weak label to any state. The corresponding trace products require the same group elements to be available more than once. A single aggregate heat coefficient of the kind studied in \cite{supp} supplies much less information.

For the conventional four-dimensional Weyl interpretation on spin manifolds, perturbative anomaly cancellation does not resolve the two images of Theorem~\ref{thm:two}. On one copy of \eqref{eq:list} the colour cubic is proportional to $2-1-1$, the two mixed non-Abelian sums to $2+2-4$ and $3-3$, and the weighted linear and cubic sums of the charges both vanish. These identities restrict to the orthogonal subgroup. The global fermion anomaly of this representation also pulls back along the subgroup inclusion. Indeed an orthogonal-subgroup bundle with connection extends along the inclusion to a $G_r$ bundle with the same associated fermion bundle. For the quotient with kernel of order six the spin bordism computation is given in \cite[Eq.~(4.45)]{DGL}. This argument concerns the restricted representation, with no assertion that the subgroup's entire bordism group vanishes.

There are several remaining physical inputs. We have fixed a complex carrier and its available tensor operations. The number $r$ is inferred from size under the proposed representation test. Selecting a vacuum with three light generations would require a dynamical argument. Global covers invisible on the carrier, interactions, gauge couplings, particle poles, and the distinction between a local gauge constraint and an internal global symmetry are not decided by these singlets. In particular the result gives a finite falsifiable condition on a proposed internal action. It does not predict that the condition is realized.

There are also purely mathematical questions. How large can the tolerated single-vector error be as a function of $r$? Can one replace the multiplicity experiment in \eqref{eq:words} by moments of a single Haar trace of a bounded order independent of $r$? In the general problem, \eqref{eq:height} gives the exponent for every loss of central rank. The leading constants depend on the short derived-invariant words, and the determinant construction alone can overestimate the required tensor degree.

\appendix
\section{Finite verification of the scalar test}\label{sec:appendix}

This appendix supplies reproducible enumeration details for Theorem~\ref{thm:scalar}. The characterization by \eqref{eq:defect}, \eqref{eq:low} and \eqref{eq:sum} uses this theorem. The identity \eqref{eq:squares} is independent of the enumeration. The single-vector theorem uses just the small word table in Lemma~\ref{lem:table}.

\subsection{The derived representations}

Use the simply connected cover of the derived group, assigning only factors active on at least one block. Every irreducible is an outer tensor product on distinct simple factors. Each degree is at most $11$ because the other four degrees are positive. Here is the list for simple factors up to this bound, up to diagram automorphisms and low-rank isomorphisms. In the table $\Sp(2n)$ acts on $\C^{2n}$, and $F$ is the defining representation.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Simple group & Nontrivial representations used\\
\midrule
$\SU(2)$ & $\Sym^j F$, $1\le j\le10$\\
$\SU(n)$, $3\le n\le11$ & $F$, and the additions in the next three rows\\
$\SU(3)$ & $\Sym^2F,\ \Sym^3 F,\ \mathrm{ad}$\\
$\SU(4)$ & $\ex^2 F,\ \Sym^2 F$\\
$\SU(5)$ & $\ex^2 F$\\
$\Sp(4)$ & $F,\ \ex^2_0 F,\ \Sym^2 F$ of degrees $4,5,10$\\
$\Sp(6),\Sp(8),\Sp(10)$ & $F$\\
$\mathrm{Spin}(n)$, $7\le n\le11$ & vector, also spin $8$ for $n=7$\\
$G_2$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
Here the subscript zero removes the invariant line. The three degree-eight representations of $\mathrm{Spin}(8)$ are permuted by triality, and only one can occur within the dimension budget. For clarity a way to check completeness from the classification and Weyl formula \cite{FH} is the following. For Dynkin labels $u_i\ge0$ the dimension is
\begin{equation}\label{eq:weyldim}
       \prod_{\alpha^\vee>0}
            \frac{\sum_i c_i(\alpha^\vee)(u_i+1)}
                 {\sum_i c_i(\alpha^\vee)},\qquad
       \alpha^\vee=\sum_i c_i(\alpha^\vee)\alpha_i^\vee .
\end{equation}
Begin at label zero and increase one coordinate by one, discarding duplicates and every branch as soon as the product exceeds $11$. Monotonicity and the simple coroot factor $u_i+1$ ensure termination. For the classical series the fundamental dimensions are binomial coefficients for exterior powers in type $A$, the differences $\binom{2n}i-\binom{2n}{i-2}$ in type $C$, and the exterior degrees before the spin nodes in types $B,D$, with spin dimensions $2^n,2^{n-1}$ respectively. These bound the ranks as in the table. In exceptional types $G_2,F_4,E_6,E_7,E_8$ the smallest nontrivial dimensions are $7,26,27,56,248$. The same calculation is implemented using simple reflections on coroots in the verification program.

For each decreasing partition of $15$ into five positive parts, form the allowed products for each part using the table. Include the empty product of degree one. When forming a product recursively split off a divisor $2$ or $3$ no larger than the square root of the degree. Retain the distinct sorted lists of simple factors and weight labels. Process the five parts in order. Within each part assign occurrences of a given group kind in reverse order of their positive representation codes. Assign any existing support of that kind or the next unused support. An index used within that part may not recur there. Retain distinct sorted assignments within the part. The first non-self-dual occurrence on a simple factor can be taken in one fixed orientation. At each later complex occurrence on that factor try both orientations. This is sufficient since simultaneous conjugation on a simple factor is a change of its parametrization. Equal-sized parts are still ordered. These conventions give the reproducible counts below, allowing equivalent presentations to recur.

\subsection{Word tables}

For each simple factor in a word, integrate its product character. Multiply the answers for the separate factors. For $\SU(n)$, $n\le5$, and $\Sp(4)$, use the Weyl character formula in the following integer form. If $m(\lambda)$ is the product weight multiplicity, the answer is
\begin{equation}\label{eq:weyl}
              \sum_{w\in\mathcal W}\det(w)\, m(\rho-w\rho)
\end{equation}
with $\rho$ half the sum of the positive roots. This follows by multiplying the character by the alternating Weyl numerator of the trivial representation and taking the coefficient at $\rho$. Use the permutation group for $\SU(n)$, comparing exponents up to a common shift. For $\Sp(4)$ use signed permutations on two coordinates with $\rho=(2,1)$ or its reversal. Weight multiplicities come from all choices of slots for a symmetric power, distinct slots for exterior powers, and the differences of the three defining weights with two zero weights for the adjoint of $\SU(3)$, omitting the diagonal differences. Negate for duals.

For $\SU(n)$ with $n\ge6$ only defining slots and duals are needed. Up to degree four the count is zero except for equal numbers $p$ on both sides, when it is $p!$. The orthogonal and symplectic defining slots in the remaining rows have counts $1,0,3$ in degrees two through four, from the pairings. The spin $8$ of $\mathrm{Spin}(7)$ has counts $1,0,4$ and the $7$ of $G_2$ has $1,1,4$. Indeed their tensor squares split as $1+7+21+35$ and $1+7+14+27$, respectively, by the highest-weight rule. Neither can share its factor with another nontrivial block in the given budget. A single active slot gives zero in every case.

For each pair $(a,b)$ loop over two multisets of block indices of sizes $a,b$, multiply by the two multinomial coefficients accounting for order, and use the signed vector normalization of \eqref{eq:span}. This constructs $P_{ab}$ without a bound on the integer charges.

\subsection{Integer elimination and stopping rules}

Use reduced rational row spans, represented by primitive integer rows with positive first nonzero component. To clear a pivot $i$ of row $v$ from $x$, replace $x$ by the primitive representative of $v_i x-x_i v$. Clear a new pivot from earlier rows too. Denote by $\mathcal E(P,t,B)$ the following collection, always using the fixed forbidden set of Section~\ref{sec:scalar}.
\begin{enumerate}
\item Start at span $B$. In a fixed order visit independent subsets of the nonzero support of $P$, adjoining indices only in increasing order. Omit forbidden elements and elements of weight $P(x)>t$.
\item At span $C$ compute $v=\sum_{x\in C}P(x)$ over the entire table. Stop this branch for $\dim C>4$ or $v>t$. For $v=t$, record $C$ if it contains no forbidden element and stop. Otherwise adjoin each eligible next vector outside $C$ with $P(x)+v\le t$.
\item Remove duplicate spans. Positive weights ensure that none of the stopping rules removes an admissible minimal span.
\end{enumerate}
For each assignment take $B\in\mathcal E(P_{30},12,0)$ with $V_{21}(B)\le5$, then $C\in\mathcal E(P_{21},5,B)$ with $V_{30}(C)\le12$. The second collection is deduplicated for each $B$. The following intermediate totals group the partitions by their largest part. In the last column every span has rank four.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Largest part & Partitions & Assignments & First spans & Joint spans\\
\midrule
11&1&3&456&0\\
10&1&16&630&0\\
9&2&48&814&0\\
8&3&318&3865&0\\
7&5&221&1377&0\\
6&6&1261&4886&266\\
5&7&923&3250&372\\
4&4&3006&3198&298\\
3&1&999&1950&600\\
\midrule
Total&30&6795&20426&1536\\
\bottomrule
\end{tabular}
\end{center}
Finally evaluate $(V_{40},V_{31},V_{22})$ at each $C$. The individual target entries occur $20,52,28$ times respectively. The two records with all entries correct have degrees $(6,3,3,2,1)$ and the central directions given in Theorem~\ref{thm:scalar}. For each of the other distinct triples subtract $(68,7,87)$, take the absolute value of their sum for the direct-sum test, or the maximum absolute difference in the chosen pair. The minima are $6$ and $(4,8,8)$ respectively.

\paragraph{Reproducibility.}
The accompanying \texttt{RD13\_Checks\_v1.py} uses the Python standard library. It implements the integer enumeration, verifies the small highest-weight catalogue, checks the one-particle contractions, and recomputes both exterior tables by a separate weight calculation. It also tests the counterexamples and the lattice construction. No random samples or measured data enter the proof.
\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup
\end{document}